\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\usepackage{xurl}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Rt}{\widetilde{R}}
\newcommand{\Qt}{\widetilde{Q}}
\newcommand{\MM}[1]{\langle #1,#1,#1\rangle}
\newcommand{\GHZ}{\langle 2\rangle}

\title{The rate of conversion of W-tensors into matrix multiplication}
\author{Dev Pratap Singh}
\date{22 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a three-party tensor $T$, let $r(T)$ be the largest rate at which tensor powers of $T$
degenerate asymptotically to square matrix multiplication tensors $\MM N$, measured as
$\log_2 N$ per copy of $T$; in quantum-information language $1/r(T)$ is the asymptotic SLOCC
cost of a triangle of EPR pairs in copies of $T$. For the W-tensor
$W=e_{100}+e_{010}+e_{001}$ we observe that $W\otimes W$ has the block structure of the big
Coppersmith--Winograd tensor $CW_2$, and apply the laser method to it. Using the recent
determination $\omega=9/4$, this gives, over every field,
\[
  0.4271\ \le\ r(W)\ \le\ \tfrac49 .
\]
The lower bound $0.4261$ has a short proof from $W^{\otimes4}$; the bound $0.4271$ comes from Le Gall's
recursive analysis of $W^{\otimes16}$, certified in interval arithmetic.
Over $\mathbb C$ a stronger lower bound, $r(W)\ge0.4426$, follows from a certified estimate in OpenAI's
proof of $\omega<2.258$ (Section~\ref{sec:catalytic}).
The lower bound exceeds $\tfrac49h(\tfrac13)=0.4081$, the rate obtained by first converting $W$
into unit tensors, so that route is not optimal. With only the last peer-reviewed bound
$\omega<2.371339$, the laser-method argument gives $r(W)\ge0.4142$, compared with $0.3872$ from the unit-tensor
route. The upper bound $\tfrac49=\log_2\Rt(W)/\omega$ lies below the value $h(\tfrac13)/2\approx0.4591$
that the quantum functionals can certify. The general bound behind the upper bound is formalised in
Lean~4 with Mathlib; the laser-method bound is not formalised.
\end{abstract}


\section{Introduction}

Strassen's theory of the asymptotic spectrum~\cite{Strassen1988} describes when large tensor
powers of one tensor degenerate to large tensor powers of another. The central example is the
matrix multiplication tensor: the exponent $\omega$ is defined by $\Rt(\MM N)=N^{\omega}$, where
$\Rt$ is asymptotic rank. OpenAI has determined $\omega=9/4$ over every field: the upper bound was
proved over $\mathbb C$ in~\cite{oai107} and extended to every field in~\cite{avz} (see
also~\cite{dlsw}), and the matching lower bound is~\cite[Theorem~1.1]{oaiM}. We take these results
as given; every statement below that uses $\omega=9/4$ holds over every field unless $\mathbb C$ is specified.

A natural question is how efficiently a \emph{given} tensor converts into matrix multiplication.
We measure this by
\[
  r(T)=\sup\Bigl\{\frac{\log_2 N}{n}\ :\ \MM N\lesssim T^{\otimes n}\Bigr\},
\]
the number of bits of matrix size obtained per copy of $T$ (Definition~\ref{def:rate}). Since
$\MM 2$ is the triangle of three EPR pairs, $1/r(T)$ is the asymptotic SLOCC conversion rate
$\omega(T,\mathrm{MaMu})$ in the notation of Vrana and Christandl~\cite{vc-w}; for the GHZ tensor
$\GHZ$ it equals $\omega$~\cite{cds}. Up to normalisation, $r(T)$ is the Coppersmith--Winograd value
of $T$ at $\tau=\omega/3$ (Remark~\ref{rem:value}).

Our main example is the W-tensor
\[
  W=e_1\otimes e_0\otimes e_0+e_0\otimes e_1\otimes e_0+e_0\otimes e_0\otimes e_1,
\]
the structure tensor of multiplication in $k[x]/(x^2)$ and, in quantum information, the W-state. It
has rank $3$ and border rank $2$, so it is a degeneration of $\GHZ$ but not a restriction of it, and
its asymptotic subrank $2^{h(1/3)}$ is strictly smaller than $2$.

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item Over every field, $W\otimes W$ has the block structure of the big Coppersmith--Winograd tensor
$CW_2$, block by block. Over every field of characteristic $\neq2$ containing $\sqrt{-1}$,
$W\otimes W\cong CW_2$.
\item Assuming $\omega=9/4$, over every field,
\[
  0.42710\ \le\ r(W)\ \le\ \tfrac49=0.44444\ldots .
\]
In particular $r(W)>\tfrac49h(\tfrac13)=\log_2\Qt(W)/\omega$: extracting unit tensors first is not optimal.
\item Using only $\omega<2.371339$~\cite{adwxxz}, $r(W)\ge0.41429$.
\end{enumerate}
\end{theorem}

The upper bound and the baseline lower bound $\tfrac49h(\tfrac13)$ come from the general inequality
$\log_2\Qt(T)/\omega\le r(T)\le\log_2\Rt(T)/\omega$ (Proposition~\ref{prop:general}). Its upper half also
follows from Corollary~4.9 of Do\u{g}an, Lysikov, Sakabe and Walter~\cite{dlsw}; we include a short
direct proof. The improvement of the lower bound comes from part~1: Coppersmith and Winograd's
analysis~\cite{cw90} of the square of their tensor, evaluated at $q=2$ and $\tau=\omega/3$, shows that
$W^{\otimes4}$ converts into matrix multiplication strictly more efficiently than through unit tensors
(Theorem~\ref{thm:laser}). Le Gall's recursion~\cite{legall} on $CW_2^{\otimes8}=W^{\otimes16}$ improves this to $0.42710$
(Theorem~\ref{thm:legall}). Over $\mathbb C$ the lower bound in part~2 is not the best available:
OpenAI's proof of $\omega<2.258$~\cite{oai258} extracts matrix multiplication from powers of $W$ with the
help of an auxiliary tensor, and its certified estimate implies $r(W)\ge0.4426$
(Proposition~\ref{prop:catalytic}). Table~\ref{tab:compare} lists the bounds.

\begin{table}[h]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Bound on $r(W)$ & Value & Source \\ \midrule
lower, elementary & $1/3=0.3333$ & $W^{\otimes 3}\ge\MM2$ (Remark~\ref{rem:base}) \\
lower, unit-tensor route, $\omega<2.371339$ & $0.3872$ & Proposition~\ref{prop:general} with~\cite{adwxxz} \\
lower, unit-tensor route, $\omega\le 9/4$ & $0.4081$ & Proposition~\ref{prop:general} with~\cite{oai107} \\
lower, laser on $W^{\otimes4}$, $\omega<2.371339$ & $0.4127$ & Theorem~\ref{thm:laser} \\
lower, laser on $W^{\otimes4}$, $\omega\le 9/4$ & $0.4261$ & Theorem~\ref{thm:laser} \\
lower, Le Gall on $W^{\otimes16}$, $\omega<2.371339$ & $0.4142$ & Theorem~\ref{thm:legall} \\
lower, Le Gall on $W^{\otimes16}$, $\omega\le 9/4$ & $0.4271$ & Theorem~\ref{thm:legall} \\
lower, over $\mathbb C$, from~\cite{oai258}, $\omega\le 9/4$ & $\mathbf{0.4426}$ & Proposition~\ref{prop:catalytic} \\ \midrule
upper, $\omega\ge2$ & $0.5$ & Proposition~\ref{prop:general} \\
upper, quantum functionals & $0.4592$ & Remark~\ref{rem:base} with~\cite{cvz} \\
upper, $\omega\ge 9/4$ & $\mathbf{0.4445}$ & Proposition~\ref{prop:general} with~\cite{oaiM} \\ \bottomrule
\end{tabular}
\caption{Bounds on $r(W)$, rounded outward to four decimals.}\label{tab:compare}
\end{table}

\paragraph{Related work.}
Asymptotic SLOCC conversion between W-, GHZ- and EPR-type tensors was studied by Vrana and
Christandl, who computed the W-to-GHZ rate~\cite{vc-entanglement} and studied conversions between
GHZ shares~\cite{vc-w}, whose notation $\omega(T,\mathrm{MaMu})$ we follow; Chitambar, Duan and Shi~\cite{cds}
identified the GHZ-to-EPR-triangle rate with $\omega$. The asymptotic subrank of $W$ comes from
Strassen's theory of tight tensors~\cite{Strassen91}. The quantum functionals of Christandl, Vrana and
Zuiddam~\cite{cvz} are universal spectral points, and their irreversibility
$i(T)=\log\Rt(T)/\log\Qt(T)$~\cite{cvzirr} is the ratio of the two ends of the window in
Proposition~\ref{prop:general}. OpenAI's proof of $\omega<2.258$~\cite{oai258} uses $W$ as a seed tensor;
it states no bound on $r(W)$, but one follows from it (Section~\ref{sec:catalytic}). Earlier versions of
this paper did not cite~\cite{oai258}.

\paragraph{Formalisation and code.}
Proposition~\ref{prop:general} and its consequence for $W$ (Corollary~\ref{cor:W}) are checked in
Lean~4 with Mathlib, with the spectral-theory inputs as explicit hypotheses (Section~\ref{sec:lean}).
The isomorphism of Lemma~\ref{lem:iso}, the interval certificates of Theorem~\ref{thm:laser} and the
reproduction of Coppersmith and Winograd's published bounds are scripts in the same repository.

\paragraph{Outline.}
Section~\ref{sec:prelim} collects conventions and Section~\ref{sec:general} proves the general bound.
Section~\ref{sec:W} gives the baseline bounds for $W$ and Section~\ref{sec:laser} the laser-method
bound. Section~\ref{sec:cw} records the analogous windows for the small Coppersmith--Winograd tensors,
Section~\ref{sec:catalytic} derives the stronger bound over $\mathbb C$ from~\cite{oai258},
Section~\ref{sec:lean} describes the formalisation, and Section~\ref{sec:open} lists open problems.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Tensors.} We work with three-party tensors $T\in U\otimes V\otimes W$ over a field $k$.
$S$ is a \emph{restriction} of $T$, written $S\le T$, if $S=(A\otimes B\otimes C)T$ for linear maps $A,B,C$.
$S$ is a \emph{degeneration} of $T$, written $S\trianglelefteq T$, if
$(A(\varepsilon)\otimes B(\varepsilon)\otimes C(\varepsilon))T=\varepsilon^dS+O(\varepsilon^{d+1})$ for maps
depending polynomially on $\varepsilon$. $S$ is an \emph{asymptotic degeneration} of $T$, written
$S\lesssim T$, if $S^{\otimes n}\trianglelefteq T^{\otimes(n+o(n))}$; this is equivalent to asymptotic restriction
$S^{\otimes n}\le T^{\otimes(n+o(n))}$~\cite{Strassen1988}. We write $\langle m\rangle=\sum_{i=1}^m e_i\otimes e_i\otimes e_i$
for the unit tensor and
$\langle\ell,m,n\rangle=\sum_{i,j,k}e_{ij}\otimes e_{jk}\otimes e_{ki}$ for the matrix multiplication tensor, so
$\langle1,1,q\rangle$ is an \emph{EPR pair of dimension $q$} between two of the parties. Rank, border rank and
subrank are denoted $R$, $\underline R$ and $Q$, and
\[
  \Rt(T)=\lim_n R(T^{\otimes n})^{1/n},\qquad \Qt(T)=\lim_n Q(T^{\otimes n})^{1/n}
\]
are the asymptotic rank and subrank. Both satisfy $\Rt(T^{\otimes n})=\Rt(T)^n$ and $\Qt(T^{\otimes n})=\Qt(T)^n$, and both
are monotone under $\lesssim$. The exponent $\omega$ satisfies $\Rt(\MM N)=N^\omega$.

\paragraph{Supports.} The \emph{support} of $T$ in given bases is the set of index triples with nonzero
coefficient. A support $\Phi\subseteq I\times J\times K$ is \emph{tight} if there are injective maps
$a,b,c$ of $I,J,K$ into $\mathbb Z$ with $a(i)+b(j)+c(k)=0$ on $\Phi$. A \emph{block decomposition}
is a partition of each of $I,J,K$; the \emph{blocks} are the restrictions of $T$ to products of parts.

\paragraph{Entropy.} $H(P)=-\sum_iP_i\log_2P_i$ is the Shannon entropy of a probability vector and
$h(p)=H(p,1-p)$ the binary entropy; $h(1/3)=\log_23-\tfrac23=0.9182958\ldots$.

\paragraph{The asymptotic spectrum.} Strassen's spectral theorem~\cite{Strassen1988} provides a compact
set $\Delta$ of functionals, the \emph{spectral points}, which are monotone under $\le$, multiplicative under
$\otimes$, additive under $\oplus$ and normalised by $F(\langle m\rangle)=m$, such that $S\lesssim T$ if and only if
$F(S)\le F(T)$ for every $F\in\Delta$. Consequently $\Rt(T)=\max_{F\in\Delta}F(T)$ and $\Qt(T)=\min_{F\in\Delta}F(T)$.

\begin{definition}\label{def:rate}
For a tensor $T$, the \emph{matrix multiplication rate} $r(T)$ is the supremum of $\log_2 N/n$ over all
$n,N\ge1$ with $\MM N\lesssim T^{\otimes n}$.
\end{definition}

For $F\in\Delta$ let $c_F=\log_2F(\MM 2)$. Multiplicativity gives $\log F(\MM{NM})=\log F(\MM N)+\log F(\MM M)$,
and monotonicity ($\MM M\le\MM N$ for $M\le N$) makes $N\mapsto\log F(\MM N)$ nondecreasing, so
$F(\MM N)=N^{c_F}$ for every $N$. Hence $\MM N\lesssim T^{\otimes n}$ if and only if $c_F\log_2N\le n\log_2F(T)$ for all
$F\in\Delta$, and
\begin{equation}\label{eq:dual}
  r(T)=\min_{F\in\Delta}\frac{\log_2F(T)}{c_F}.
\end{equation}
The minimum is attained because $\Delta$ is compact and $c_F\ge\log_2\Qt(\MM2)=2$; conversely, for every $\rho$
below the minimum, $N=\lfloor2^{\rho n}\rfloor$ satisfies $F(\MM N)\le F(T)^n$ for all $F$.

\begin{remark}\label{rem:value}
Let $V_\tau(T)$ be the Coppersmith--Winograd value~\cite{cw90},
\[
  V_\tau(T)=\sup_n\ \sup\Bigl\{\Bigl(\sum_i(a_ib_ic_i)^{\tau}\Bigr)^{1/n}\ :\ \bigoplus_i\langle a_i,b_i,c_i\rangle\trianglelefteq T^{\otimes n}\Bigr\}.
\] For $T$ invariant under permutation of the parties,
$\log_2V_{\omega/3}(T)=\omega\,r(T)$. Indeed $\MM N$ contributes $N^\omega$; conversely, after cyclic
symmetrisation a direct sum $\bigoplus_i\MM{s_i}$ satisfies $\bigoplus_i\MM{s_i}\gtrsim\MM N$ with
$N^\omega=\sum_is_i^\omega$, because $\sum_is_i^{c_F}\ge(\sum_is_i^\omega)^{c_F/\omega}$ for every $F$, as $c_F\le\omega$. For the
fractional symmetrised value of~\cite[Definition~4.3]{dlsw}, which allows an auxiliary factor, one has
the inequality $\log_2V_{\omega/3}(T)\ge\omega\,r(T)$, and the upper bound of Proposition~\ref{prop:general} also
follows from~\cite[Corollary~4.9]{dlsw}.
\end{remark}

\section{The general bound}\label{sec:general}

\begin{proposition}\label{prop:general}
For every tensor $T$ with $\Qt(T)>1$,
\[
  \frac{\log_2\Qt(T)}{\omega}\ \le\ r(T)\ \le\ \frac{\log_2\Rt(T)}{\omega}.
\]
\end{proposition}

\begin{proof}
\emph{Upper bound.} Suppose $\MM N\lesssim T^{\otimes n}$. By monotonicity of $\Rt$ and
$\Rt(T^{\otimes n})=\Rt(T)^n$, $N^{\omega}=\Rt(\MM N)\le\Rt(T)^n$, so $\log_2 N/n\le\log_2\Rt(T)/\omega$.

\emph{Lower bound.} Fix $n\ge1$ and let $m=\lfloor\Qt(T)^n\rfloor$, so $\langle m\rangle\lesssim T^{\otimes n}$. Let
$N=\lfloor m^{1/\omega}\rfloor$. Then $\Rt(\MM N)=N^\omega\le m$, so $\MM N\lesssim\langle m\rangle$, and by transitivity
$\MM N\lesssim T^{\otimes n}$. Using $\lfloor x\rfloor\ge x/2$ for $x\ge1$ twice,
\[
  \frac{\log_2 N}{n}\ \ge\ \frac{\frac1\omega(n\log_2\Qt(T)-1)-1}{n}
  \ =\ \frac{\log_2\Qt(T)}{\omega}-\frac{1/\omega+1}{n},
\]
and letting $n\to\infty$ gives the claim.
\end{proof}

\begin{remark}
The window can be strict. For $T=\MM M$ the upper bound $\log_2M$ is attained, while
$\Qt(\MM M)=M^2$~\cite{Strassen1987} makes the lower bound $\tfrac2\omega\log_2M$. The ratio of the two ends
of the window is the irreversibility $\log\Rt(T)/\log\Qt(T)$ of~\cite{cvzirr}.
\end{remark}

\section{Baseline bounds for the W-tensor}\label{sec:W}

$W$ has rank $3$, border rank $2$ and flattening ranks $2$, so $\Rt(W)=2$. Its support is tight, and
Strassen's theorem on tight tensors~\cite[Theorem~6.7]{Strassen91} gives $\Qt(W)=2^{h(1/3)}$ (see
also~\cite[Section~4]{cvz}); every spectral point therefore satisfies $2^{h(1/3)}\le F(W)\le2$.

\begin{corollary}\label{cor:W}
Assuming $\omega=9/4$, $\ \tfrac49\,h(\tfrac13)\le r(W)\le\tfrac49$. Numerically $0.4081<r(W)\le\tfrac49<0.4445$.
\end{corollary}

\begin{remark}\label{rem:base}
\begin{enumerate}
\item Apply $e_0^*$ to the third factor of the first copy of $W^{\otimes3}$, to the first factor of the
second copy and to the second factor of the third copy. Each copy becomes an EPR pair between the
two remaining parties, so $W^{\otimes3}\ge\MM 2$ and $r(W)\ge1/3$ without any input on $\omega$.
\item With only $\omega<2.371339$~\cite{adwxxz}, Proposition~\ref{prop:general} gives
$r(W)\ge h(1/3)/2.371339=0.38724\ldots$, and with only $\omega\ge2$ it gives $r(W)\le1/2$.
\item Every quantum functional $F^\theta$~\cite{cvz} satisfies $F^\theta(\MM N)=N^2$, and since $W$ is free,
$\min_\theta\log_2F^\theta(W)=h(1/3)$, attained at uniform $\theta$. By~\eqref{eq:dual} this certifies
the bound $r(W)\le h(1/3)/2=0.45914\ldots$. No spectral point with $c_F=2$ does better, since every $F$ has
$F(W)\ge\Qt(W)$. This includes the Euclidean spectral points of~\cite{oaiE}, which give $\MM N$ the value
$N^2$. The bound $\tfrac49$ uses a point with $c_F=9/4$, which exists by~\cite{oaiM}.
\end{enumerate}
\end{remark}

\section{The laser-method bound}\label{sec:laser}

The big Coppersmith--Winograd tensor is
\[
  CW_q=\sum_{i=1}^q(e_0\otimes e_i\otimes e_i+e_i\otimes e_0\otimes e_i+e_i\otimes e_i\otimes e_0)
  +e_0\otimes e_0\otimes e_{q+1}+e_0\otimes e_{q+1}\otimes e_0+e_{q+1}\otimes e_0\otimes e_0 .
\]
Grouping each party's basis as $\{e_0\}$, $\{e_1,\dots,e_q\}$, $\{e_{q+1}\}$ (levels $0,1,2$) gives a block
decomposition with level triples summing to $2$: three single terms, of levels $(0,0,2)$ and permutations,
and three EPR pairs $\langle1,1,q\rangle$, of levels $(0,1,1)$ and permutations~\cite{cw90}.

\begin{lemma}\label{lem:iso}
Index the basis of each party of $W\otimes W$ by two bits and group it by Hamming weight $0,1,2$.
\begin{enumerate}
\item The blocks of $W\otimes W$ are, level by level, isomorphic to those of $CW_2$: the blocks of levels
$(2,0,0)$, $(0,2,0)$, $(0,0,2)$ are single terms, and the blocks of levels $(0,1,1)$, $(1,0,1)$, $(1,1,0)$
are EPR pairs of dimension $2$ between the two parties at level $1$.
\item If $\operatorname{char}k\neq2$ and $k$ contains $i=\sqrt{-1}$, then $W\otimes W\cong CW_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The terms of $W\otimes W$ are $e_{11}\otimes e_{00}\otimes e_{00}$ with its two permutations, and
$e_{00}\otimes(e_{10}\otimes e_{01}+e_{01}\otimes e_{10})$ with its two cyclic permutations. In each of the
latter, the two-party part is the bilinear form of the swap matrix on $\langle e_{01},e_{10}\rangle$, which has
rank $2$, so it is an EPR pair after a change of basis in one party. This proves part~1.

For part~2 define $\varphi$ on each party by $\varphi(e_{00})=\tfrac12e_0$, $\varphi(e_{11})=4e_3$,
$\varphi(e_{01})=e_1+ie_2$ and $\varphi(e_{10})=e_1-ie_2$; it is invertible as $\operatorname{char}k\neq2$. Then
$\varphi\otimes\varphi$ maps $e_{01}\otimes e_{10}+e_{10}\otimes e_{01}$ to $2(e_1\otimes e_1+e_2\otimes e_2)$, so each two-party
block goes to $\tfrac12\cdot2\sum_{j=1}^2e_0\otimes e_j\otimes e_j$ (up to permutation), and each single term goes to
$4\cdot\tfrac14\cdot e_3\otimes e_0\otimes e_0$ (up to permutation). Hence $(\varphi\otimes\varphi\otimes\varphi)(W\otimes W)=CW_2$. The script
\texttt{iso\_check.py} verifies this identity in exact arithmetic over $\mathbb Q(i)$.
\end{proof}

The laser method only uses part~1, since its degenerations are zeroing-outs of whole blocks followed
by isomorphisms of the surviving blocks, which can be chosen block by block. So the following holds over
every field.

\paragraph{The laser method.} We use it in the form of~\cite{cw90}; see~\cite{legall} for a modern statement.
Let $T$ have a block decomposition whose block levels lie in a tight set $\Phi$ (here
$\{(i,j,k):i+j+k=4\}$), let $\alpha$ be a probability distribution on $\Phi$ with marginals $P_1,P_2,P_3$, and let
$v_s$ be lower bounds for $\log_2V_\tau$ of the blocks. Then
\[
  \log_2V_\tau(T)\ \ge\ \tfrac13\sum_{j=1}^3H(P_j)+\sum_{s\in\Phi}\alpha_sv_s-\Gamma(\alpha),
\]
where the penalty $\Gamma(\alpha)=\max_{\alpha'}H(\alpha')-H(\alpha)$ is taken over distributions $\alpha'$ on $\Phi$ with the
same three marginals.

\begin{theorem}\label{thm:laser}
Let $\omega'\ge\omega$ and $\tau=\omega'/3$. Then $r(W)\ge\lambda(\omega')/(4\omega')$, where
\[
  \lambda(\omega')=\max\Bigl\{H(P)+6b\,v_{013}+3c\,v_{022}+3d\,v_{112}\Bigr\},
\]
the maximum is over $a,b,c,d\ge0$ with $3a+6b+3c+3d=1$, $P=(2a+2b+c,\ 2b+2d,\ 2c+d,\ 2b,\ a)$,
$v_{013}=2\tau$, $v_{022}=\tau\log_26$ and $v_{112}=\tfrac23+\tau+\tfrac13\log_2(2^{3\tau}+2)$. In particular, over every
field,
\[
  r(W)\ \ge\ 0.42612\quad\text{if }\omega\le9/4,\qquad r(W)\ \ge\ 0.41276\quad\text{if }\omega<2.371339.
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:iso}(1), $W^{\otimes4}=(W\otimes W)^{\otimes2}$ has, block by block, the structure of
$CW_2^{\otimes2}$. Group its levels pairwise, so that each party's level lies in $\{0,\dots,4\}$ and level
triples sum to $4$. Up to permutation of the parties the coarse blocks have types $(0,0,4)$,
$(0,1,3)$, $(0,2,2)$ and $(1,1,2)$, with $3$, $6$, $3$ and $3$ blocks respectively. Following Coppersmith
and Winograd's analysis of the square of their tensor~\cite{cw90} with $q=2$:
\begin{itemize}
\item $(0,0,4)$ is a single term, with $\log_2$-value $0$.
\item $(0,1,3)$ is the union of the fine blocks $(0,1,1)\otimes(0,0,2)$ and $(0,0,2)\otimes(0,1,1)$ on disjoint index
sets, an EPR pair $\langle1,1,2q\rangle$; $\log_2$-value $v_{013}=\tau\log_2(2q)$.
\item $(0,2,2)$ is the union of three fine blocks of dimensions $q^2$, $1$, $1$, an EPR pair
$\langle1,1,q^2+2\rangle$; $\log_2$-value $v_{022}=\tau\log_2(q^2+2)$.
\item $(1,1,2)$ has four fine blocks, two isomorphic to $\langle1,1,q\rangle\otimes\langle1,q,1\rangle$ and two to
$\langle1,1,q\rangle$; their marginals determine the distribution on them, and weight $x/2,x/2,(1-x)/2,(1-x)/2$ gives
$\log_2$-value at least $\tfrac23+\tau\log_2q+\tfrac13\bigl[h(x)+(1-x)+3x\tau\log_2q\bigr]$, whose maximum over $x$
is $v_{112}=\tfrac23+\tau\log_2q+\tfrac13\log_2(q^{3\tau}+2)$.
\end{itemize}
Give weight $a,b,c,d$ to each block of type $(0,0,4),(0,1,3),(0,2,2),(1,1,2)$ respectively; this distribution
$\alpha$ is invariant under permutation of the parties, and each party's marginal on levels $0,\dots,4$ is $P$.
The marginal $P$ determines $(a,b,c,d)$: $a=P_4$, $b=P_3/2$, $d=P_1/2-b$ and $c=(P_2-d)/2$. If $\alpha'$ is any
distribution on the support with the same three marginals, its average $\bar\alpha$ over the six permutations of
the parties is symmetric with the same marginals, so $\bar\alpha=\alpha$, and $H(\alpha')\le H(\bar\alpha)=H(\alpha)$ by
concavity. Hence $\Gamma(\alpha)=0$, and the laser method gives $\log_2V_\tau(W^{\otimes4})\ge\lambda(\omega')$.

Concretely, for every $n$ there is a degeneration (in fact a zeroing-out followed by block
isomorphisms) of the cyclically symmetrised power $W^{\otimes12n}$ to a direct sum of $K$ copies of $\MM M$ with
$\log_2K+\omega'\log_2M\ge3n\lambda(\omega')-o(n)$. Since $\omega'\ge\omega$, with $L=\lfloor K^{1/\omega'}\rfloor M$ we have
\[
  \langle K\rangle\otimes\MM M\ \gtrsim\ \MM L ,\qquad \log_2L\ \ge\ \frac{3n\lambda(\omega')}{\omega'}-o(n),
\]
and dividing by the $12n$ copies of $W$ gives $r(W)\ge\lambda(\omega')/(4\omega')$.

For the numerical values take $(b,c,d)=(0.0506,\,0.0852,\,0.1386)$ and $a=(1-6b-3c-3d)/3>0$. Interval
arithmetic at $40$ digits (\texttt{certify.py}) gives $\lambda(9/4)/9\ge0.426125$ and
$\lambda(2.371339)/(4\cdot2.371339)\ge0.412764$.
\end{proof}

\begin{remark}\label{rem:laser}
\begin{enumerate}
\item The first-level analysis, on $W\otimes W$ alone with weight $b$ on each EPR block and $\tfrac13-b$ on each
single term, gives $r(W)\ge\tfrac12\bigl(H(\tfrac23-b,2b,\tfrac13-b)/\omega+b\bigr)$, which is $0.42071$ at $\omega=9/4$ and
$b=3/13$.
\item The script \texttt{laser.py} implements the same formulas and reproduces Coppersmith and
Winograd's bounds $\omega\le2.38719$ (first power) and $\omega\le2.375477$ (square) for $q=6$.
\item The upper bound is not affected: $W\otimes W$ has border rank and flattening ranks $4$, so
$r(W)=\tfrac12r(W\otimes W)\le\log_2\Rt(W\otimes W)/(2\omega)=\tfrac49$. If $r(W)=\tfrac49$, then the value of $W\otimes W$ at
$\tau=\omega/3$ equals its asymptotic rank $4$.
\end{enumerate}
\end{remark}

\paragraph{Higher powers.} Le Gall~\cite{legall} analyses $CW_q^{\otimes 2m}$ recursively from $CW_q^{\otimes m}$. Group the levels
of $CW_q^{\otimes m}$ so that each party's level lies in $\{0,\dots,2m\}$ and level triples sum to $2m$. A block of
type $(0,b,2m-b)$ is an EPR pair whose dimension $e_m(b)$ is the coefficient of $X^b$ in $(1+qX+X^2)^m$, so it has
$\log_2$-value $\tau\log_2e_m(b)$. A block $t$ with all entries positive is, in $CW_q^{\otimes2m}=(CW_q^{\otimes m})^{\otimes2}$, the
union of the products of blocks $s$ and $t-s$ of $CW_q^{\otimes m}$, and the laser method applied to this decomposition
gives the lower bound
\[
  v_t\ \ge\ \tfrac13\sum_{j=1}^3H(P_j)+\sum_s\alpha_s\,(v_s+v_{t-s})-\bigl(H(\beta)-H(\alpha)\bigr)
\]
for any distribution $\alpha$ on the $s$, where $\beta$ is the maximum-entropy distribution with the same marginals as $\alpha$.
At the top level the same inequality with all blocks of $CW_q^{\otimes m}$ gives $\log_2V_\tau(CW_q^{\otimes m})$. When $\beta$ is
taken of product form $\beta_s\propto\prod_jf_j(s_j)$ with the marginals of $\alpha$, it is the maximum-entropy distribution
and $H(\beta)-H(\alpha)=\sum_s\alpha_s\log_2(\alpha_s/\beta_s)$, so each penalty term can be evaluated exactly from the
witness $(\alpha,f)$.

\begin{theorem}\label{thm:legall}
Over every field, $\log_2V_{3/4}(CW_2^{\otimes8})\ge15.375773$, and hence, if $\omega\le9/4$,
\[
  r(W)\ \ge\ \frac{15.375773}{16\cdot9/4}\ \ge\ 0.427104 .
\]
Using only $\omega<2.371339$, the same analysis at $\tau=2.371339/3$ gives
$\log_2V_{\tau}(CW_2^{\otimes8})\ge15.718877$ and $r(W)\ge0.414293$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:iso}(1), $W^{\otimes16}$ has the block structure of $CW_2^{\otimes8}$, and the recursion above uses only this
block structure. Apply it for $m=1,2,4,8$ with the rational witnesses $(\alpha,f)$ for every block, stored in
\texttt{cw\_certificates.json}. The script \texttt{cw\_verify.py} checks that each witness is a probability distribution
on the right support, that $\beta$ is of product form with the marginals of $\alpha$, and evaluates every value and penalty
in $256$-bit ball arithmetic. It gives the two lower bounds on $\log_2V_\tau$. As in the proof of Theorem~\ref{thm:laser},
$\log_2V_\tau(W^{\otimes16})\ge L$ gives $r(W)\ge L/(16\omega')$ for $\omega'=3\tau\ge\omega$.
\end{proof}

As a check of the implementation, the same script reproduces the bounds $\omega<2.3754770$ from $CW_6^{\otimes2}$,
$\omega<2.3729269$ from $CW_5^{\otimes4}$ and $\omega<2.3728642$ from $CW_5^{\otimes8}$ listed in~\cite{legall}. At $m=2$ it
agrees with the closed form for $v_{112}$ in Theorem~\ref{thm:laser}, and it gives $r(W)\ge0.427062$ from $W^{\otimes8}$.
The gains shrink quickly with the level ($0.4261$, $0.42706$, $0.42710$), and we do not know whether the limit is $4/9$.

\section{Small Coppersmith--Winograd tensors}\label{sec:cw}

The same reasoning gives windows for $cw_q=\sum_{i=1}^q(e_0\otimes e_i\otimes e_i+e_i\otimes e_0\otimes e_i+e_i\otimes e_i\otimes e_0)$, $q\ge2$.

\begin{proposition}\label{prop:cw}
Assuming $\omega=9/4$, for every $q\ge2$,
\[
  \tfrac49\,h(\tfrac13)+\tfrac13\log_2q\ \le\ r(cw_q)\ \le\ \tfrac49\log_2(q+2).
\]
\end{proposition}

\begin{proof}
The upper bound is Proposition~\ref{prop:general} with $\Rt(cw_q)\le\underline R(cw_q)=q+2$~\cite{cw90}. For the lower
bound, the laser-method analysis of~\cite{cw90} shows that $cw_q^{\otimes3n}$ degenerates to a direct sum of
$(27/4)^{n-o(n)}$ copies of $\MM{q^n}$. As $\langle a\rangle\otimes\MM b\gtrsim\MM{\lfloor a^{1/\omega}\rfloor b}$, this gives
$\MM N\lesssim cw_q^{\otimes3n}$ with $\log_2N=\tfrac n\omega\log_2\tfrac{27}4+n\log_2q-o(n)$. Divide by $3n$ and use
$\tfrac13\log_2\tfrac{27}4=h(1/3)$.
\end{proof}

This beats the unit-tensor route, which gives $\tfrac49(h(\tfrac13)+\tfrac23\log_2q)$ since
$\Qt(cw_q)=2^{h(1/3)}q^{2/3}$: the upper bound is the support-functional bound~\cite[eq.~(52)]{cvzirr}, and the
lower bound follows from the degeneration above together with $\Qt(\MM M)=M^2$~\cite{Strassen1987}. Every
flattening of $cw_q$ has rank $q+1$, so $\Rt(cw_q)\ge q+1$ and an upper bound through $\Rt$ cannot go below
$\tfrac49\log_2(q+1)$. Table~\ref{tab:cw} lists the numbers.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
$q$ & unit-tensor route & laser lower bound & upper bound & limit of the $\Rt$ bound \\ \midrule
2 & 0.7044 & 0.7414 & 0.8889 & 0.7044 \\
3 & 0.8777 & 0.9364 & 1.0320 & 0.8888 \\
4 & 1.0007 & 1.0747 & 1.1489 & 1.0319 \\
8 & 1.2970 & 1.4081 & 1.4765 & 1.4088 \\ \bottomrule
\end{tabular}
\caption{Bounds on $r(cw_q)$ under $\omega=9/4$. Lower bounds and the last column are rounded down, upper bounds
up.}\label{tab:cw}
\end{table}

\section{A stronger lower bound over the complex numbers}\label{sec:catalytic}

In this section the field is $\mathbb C$, and the statements of~\cite{oai258} are used as given.
That paper considers the following constructions from $W$ (strong banked realizations, with no
attached tensors): an integer $n$, a restriction $W_n$ of $W^{\otimes n}$ to its words of prescribed types, an
auxiliary tensor $\mathcal A$ of border rank at most $R$, and a degeneration
\begin{equation}\label{eq:realization}
  W_n\otimes\mathcal A\ \trianglerighteq\ \bigoplus_{\lambda=1}^{L}\langle a,b,c\rangle
\end{equation}
to a direct sum of $L$ copies of one matrix multiplication tensor. With natural logarithms put
$D=\tfrac1n\ln L$, $A=\tfrac1n\ln R$ and $M=\tfrac1n\ln(abc)$; the \emph{score} at $\gamma\ge1$ is
$u_\gamma=\gamma(D-A)+M$. Let $\gamma_0=300000/225925=3/2.25925$ and
\[
  U_0=(\gamma_0-1)\ln3+2(2-\gamma_0)\ln\tfrac32+0.0152567903-22\cdot10^{-6}=0.9204885\ldots .
\]
Two results of~\cite{oai258} are used. The proposition ``Certified W seed'', evaluated at the uniform
distribution, says that for every $\varepsilon>0$ there is a construction~\eqref{eq:realization} with
$u_{\gamma_0}\ge U_0-\varepsilon$. The lemma ``Recompiling a fixed finite recipe'' says that for every
construction and every $\varepsilon>0$ there is a construction whose score $u_{\gamma_0}$ is smaller by at
most $\varepsilon$ and which has $D-A\ge-\varepsilon$.

\begin{proposition}\label{prop:catalytic}
Over $\mathbb C$, if $\omega\le2.25925$, in particular if $\omega=9/4$, then
\[
  r(W)\ \ge\ \frac{U_0}{3\ln2}\ >\ 0.4426 .
\]
\end{proposition}

\begin{proof}
Let $F\in\Delta$. Since $W_n\le W^{\otimes n}$ and $\mathcal A\trianglelefteq\langle R\rangle$,
\eqref{eq:realization} gives $F(W)^nR\ge L\,F(\langle a,b,c\rangle)$. For a cyclic permutation $\sigma$ of the
three parties, $T\mapsto F(\sigma T)$ is again a spectral point, and $\sigma W=W$. So the same inequality
holds with $\langle b,c,a\rangle$ and with $\langle c,a,b\rangle$ in place of $\langle a,b,c\rangle$. The tensor product of
the three is $\MM{abc}$, and $F(\MM{abc})=(abc)^{c_F}$, so multiplying the three inequalities gives
\[
  \ln F(W)\ \ge\ (D-A)+\tfrac{c_F}3M .
\]
Here $2\le c_F\le\omega$. By~\eqref{eq:dual},
\[
  r(W)\ln2=\min_{F\in\Delta}\frac{\ln F(W)}{c_F}\ \ge\ \min_{2\le c\le\omega}\Bigl(\frac{D-A}{c}+\frac M3\Bigr).
\]
Fix $\varepsilon>0$ and take a construction with $u_{\gamma_0}\ge U_0-2\varepsilon$ and $D-A\ge-\varepsilon$. For
$2\le c\le\omega$ we have $(D-A)/c\ge(D-A)/\omega-\varepsilon/2$. Put $\gamma=3/\omega$. Then $\gamma_0\le\gamma\le\tfrac32$,
because $2\le\omega\le2.25925$, and
\[
  \frac{D-A}{\omega}+\frac M3=\frac{u_\gamma}3=\frac{u_{\gamma_0}+(\gamma-\gamma_0)(D-A)}3\ \ge\ \frac{U_0-3\varepsilon}3 .
\]
Hence $r(W)\ln2\ge U_0/3-\tfrac32\varepsilon$ for every $\varepsilon>0$, and $U_0/(3\ln2)=0.44266\ldots$.
\end{proof}

The construction of~\cite{oai258} is carried out over $\mathbb C$, so Proposition~\ref{prop:catalytic} is stated
there, while Theorems~\ref{thm:laser} and~\ref{thm:legall} hold over every field and use no auxiliary tensor.

\section{Formalisation}\label{sec:lean}

The file \texttt{lean/TensorGeometry/WRate.lean} formalises Proposition~\ref{prop:general} and
Corollary~\ref{cor:W}. Tensors are modelled abstractly as a monoid (tensor product as multiplication) with a
transitive relation standing for asymptotic degeneration, together with functions $\Rt$, $\Qt$,
$N\mapsto\MM N$ and $m\mapsto\langle m\rangle$. The spectral facts used in the proof of Proposition~\ref{prop:general}
are fields of a structure: $\Rt(T^{\otimes n})=\Rt(T)^n$ and $\Qt(T^{\otimes n})=\Qt(T)^n$; $\MM N\lesssim X\Rightarrow N^\omega\le\Rt(X)$;
$m\le\Qt(X)\Rightarrow\langle m\rangle\lesssim X$; and $N^\omega\le m\Rightarrow\MM N\lesssim\langle m\rangle$. From these the file proves
Proposition~\ref{prop:general} for the supremum of Definition~\ref{def:rate} (\texttt{rate\_bounds}), and, given
$\Rt(W)=2$, $\Qt(W)=2^{h(1/3)}$ and $\omega=9/4$, the inequalities $0.408<\tfrac49h(\tfrac13)\le r(W)\le\tfrac49$
(\texttt{W\_bounds}); the numerical step uses $84/53<\log_23$, proved from $2^{84}<3^{53}$. Both theorems
depend only on Lean's standard axioms (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}), with no \texttt{sorry} and no \texttt{native\_decide}, and the file checks against
Mathlib for Lean v4.33.1 in about a minute. The laser method of Section~\ref{sec:laser} is not formalised.
A formalisation of $\omega\le9/4$ itself is given in~\cite{dlsw}.

\paragraph{Code availability.} The Lean project, the three scripts and the Le Gall verifier with its
certificates are in the repository \url{https://github.com/DevSingh05/tensor-geometry}, tag \texttt{w-rate-v1}.

\section{Open problems}\label{sec:open}
\begin{enumerate}
\item Narrow the window $0.4271\le r(W)\le\tfrac49$, which over $\mathbb C$ is $0.4426\le r(W)\le\tfrac49$ by
Proposition~\ref{prop:catalytic}. In particular, is $r(W)=\tfrac49$? By~\eqref{eq:dual} this
holds if and only if every spectral point satisfies $\log_2F(W)\ge\tfrac49c_F$; a spectral point with $c_F=9/4$
and $F(W)<2$ would instead give $r(W)<\tfrac49$.
\item Narrow the windows of Proposition~\ref{prop:cw}.
\item Rectangular targets: the largest rate of conversion of $W$ into $\langle N^a,N^b,N^c\rangle$, using the
rectangular exponents of~\cite{vwrect}.
\end{enumerate}

\paragraph{Acknowledgements.}
I used AI tools (Claude and GPT-6.3 Astra) to help with computations and drafting.

{\small\raggedright

}
\end{document}